\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.1in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\definecolor{ink}{RGB}{19,68,99}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Prescribing the typical leaf of a compact foliation},
pdfauthor={Nuutti Kuosa}]{hyperref}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem*{question}{Question}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\HH}{\mathbb H}
\newcommand{\F}{\mathcal F}
\newcommand{\dd}{\mathrm d}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Hol}{Hol}
\DeclareMathOperator{\Imag}{Im}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Prescribing the typical leaf\\[2pt]of a compact foliation\par}
\vspace{0.7em}
{\large Nuutti Kuosa\par}
{\footnotesize\href{https://orcid.org/0009-0003-4770-6289}{ORCID 0009-0003-4770-6289}\par}
\end{center}
\begin{abstract}
Let \(F\) be any closed connected smooth manifold of positive dimension \(p\).
We construct a smooth foliation of a closed connected manifold in which
all leaves are compact, every leaf with trivial holonomy is diffeomorphic to
\(F\), and the leaves with infinite holonomy fill a nonempty smooth
hypersurface. These leaves are tori with faithful holonomy, yet every
holonomy germ agrees with the identity to all orders. Codimension
\(1+(p+1)(2p+3)\) suffices. This answers Vogt's Question A.1.2
in Langevin's list in the smooth category with unrestricted codimension.
A separate real analytic example in codimension eight has typical leaf \(S^3\).
\end{abstract}

\section{The question}

A \emph{compact foliation} is a regular foliation all of whose leaves are
compact. We call a leaf \emph{typical} if its holonomy group is trivial
and write \(B_{\F}\) for the first bad set, the union of leaves with
infinite holonomy.
By Epstein's local criterion \cite[Theorem 4.2]{Epstein}, this is the
set where leaf volumes are locally unbounded. Here and below a closed
manifold is compact without boundary.

Vogt \cite[pp.~230--231, Proposition 2.1 on p.~235]{Vogt} realized
prescribed closed connected real analytic typical leaves on noncompact
manifolds in every codimension at least two. He asked whether the
topology of a typical leaf is restricted when the ambient manifold is
compact and \(B_{\F}\ne\varnothing\). This is Question A.1.2 in
Langevin's list \cite{Langevin}, which asks, ``In particular,
is it possible to have simply connected leaves in such a foliation?'' Gogolev \cite[\S1.3.3]{Gogolev} also
records the latter question in discussing compact center foliations.
We consider foliations without any dynamical realization requirement.

\begin{theorem}\label{main}
Let \(F\) be a closed connected smooth \(p\)-manifold, \(p\ge1\).
Suppose \(F\) is covered by \(m\) open sets on each of which \(TF\)
is trivial. For every integer
\[
                       q\ge 1+m(2p+3)
\]
there is a closed connected smooth \((p+q)\)-manifold \(M\)
with a \(C^\infty\) compact foliation \(\F\) of codimension \(q\)
having the following properties.
\begin{enumerate}
\item \(B_{\F}\) is a nonempty connected embedded hypersurface.
Its complement is connected and carries a product foliation by copies of \(F\).
\item Each leaf in \(B_{\F}\) is a \(p\)-torus, and its holonomy
representation is injective. In particular its holonomy group is \(\Z^p\).
\item Every element of every holonomy group agrees to all orders
with the identity at its base point.
\end{enumerate}
One can always take \(m\le p+1\).
\end{theorem}

\paragraph{Answer to A.1.2.}
The question leaves the codimension free. In Theorem~\ref{main} the
typical leaves fill \(M\setminus B_{\F}\) and all have the prescribed
type \(F\). Thus every closed connected smooth manifold of positive
dimension occurs, even as the sole typical leaf type. In particular
one can take \(F\) simply connected. Proposition~\ref{quat} gives an
independent example with \(F=S^3\). We make no claim for topological
manifolds that admit no smooth structure.

For parallelizable \(F\), \(m=1\) gives \(q\ge 2p+4\).
The two open sets obtained by deleting opposite poles of \(S^2\)
give \(m=2\), so every \(q\ge15\) permits simply connected typical
leaves of Euler characteristic two. The limiting tori have Euler
characteristic zero. Thus the criterion in \cite[pp.~13--14]{EMS}
requiring all leaf Euler characteristics to be positive or all
negative does not apply. In dimension zero every holonomy group is trivial, so
\(B_{\F}\) would be empty. We make no assertion of optimality for the bound on \(q\).

\paragraph{Strategy.}
In the circle examples of Sullivan \cite{Sullivan} and Epstein--Vogt
\cite{EV}, compactness of all leaves is compatible with unbounded periods.
We build on the nilmanifold example of Thurston and the translated
graphs of Edwards in the addenda to \cite[pp.~10--11]{Sullivan}.
As Vogt explains \cite[p.~231]{Vogt}, one can look for a family of
fibrations whose fibers grow in volume while their tangent spaces
converge to those of a second compact foliation. In his noncompact
realization \cite[pp.~233--235]{Vogt} graphs are determined by a
Morse function and critical levels are deleted at the limiting
parameter. We retain the entire limiting slice by turning the graph
directions into central torus directions.
Section~\ref{spheres} gives a short example in which quaternionic
multiplication supplies all these directions at once.

For general \(F\) a global identification of \(TF\) with the central
directions would force \(F\) to be parallelizable. Instead we introduce
one nilmanifold factor for each local trivialization. The central
directions of a later factor can replace those of an earlier one on
overlaps. The essential point is to perform this operation on the
\emph{current} plane field, even where it no longer projects onto \(TF\).
Lemma~\ref{forms} supplies the required one-forms with a target dimension
independent of the number of earlier factors.

\section{Central tori and a test for holonomy}\label{tori}

Let \(H\) be a real vector space with a fixed basis and let
\(B:H\times H\to\R^p\) be alternating bilinear with integer
coefficients. In the following group \(G=H\times\R^p\) we use the law
\[
             (b,z)(b',z')=(b+b',z+z'+B(b,b')).
\]
Bilinearity gives associativity and alternation gives
\((b,z)^{-1}=(-b,-z)\). Integrality makes
\(\Gamma=\Z^{\dim H}\times\Z^p\) a discrete subgroup.
One can first reduce \(b\) modulo the integer lattice by left
multiplication and then reduce \(z\) by a central translation.
Thus \(N=\Gamma\backslash G\) is closed. Left trivialization gives
the following form on \(G\), which descends to \(N\):
\begin{equation}\label{maurer}
                  (\dd b,\dd z-B(b,\dd b)).
\end{equation}
The right orbits of the central subgroup \(Z=\{0\}\times\R^p\)
are the fibers of the projection of \(N\) onto the horizontal torus
\(H/\Z^{\dim H}\). They are embedded copies of
\(\T^p=\R^p/\Z^p\), since the stabilizer at every point is \(\Z^p\).
Each is \(\pi_1\)-injective in \(N\). Indeed, in the contractible
universal cover \(G\) a loop of class \(k\in\Z^p\) lifts from \(g\)
to \(g(0,k)\).

We call holonomy \emph{faithful} when the homomorphism from the
leaf fundamental group to germs on a transversal is injective.

\begin{lemma}\label{loop}
Let \(L\) be a leaf of a smooth foliation of \(M\), and let
\(P:M\to N\) be continuous with \(P|_L\) injective on fundamental
groups. Fix a transversal \(\Sigma\) through \(x_0\in L\).
Suppose every neighborhood of \(x_0\) in \(\Sigma\) meets a leaf on
which all loops have null-homotopic image under \(P\). Then \(L\)
has faithful holonomy.
\end{lemma}
\begin{proof}
Let a loop at \(x_0\) have identity holonomy germ. Subdivide it into
arcs lying in individual plaques of a finite chain of foliation
boxes. Take transversals at the subdivision points, using \(\Sigma\)
at both ends. Shrink a disk \(D\subset\Sigma\) about \(x_0\) so that
every partial composite of the plaque maps is defined on \(D\)
and the full composite is the identity there.

In each box join the moving endpoints by a straight segment in
convex plaque coordinates. For each \(y\in D\) these segments form
a closed loop continuous in the leaf topology. They depend
continuously on \(y\) in \(M\). At \(x_0\) the loop is homotopic
to the original one within the plaques. Moving \(y\) along a path
in \(D\) to a point as in the hypothesis gives a free homotopy
to a loop with null-homotopic projection. The original loop thus
has null-homotopic projection, and injectivity gives the claim.
\end{proof}

\section{An analytic example with spherical leaves}\label{spheres}

\begin{proposition}\label{quat}
There is a real analytic compact foliation of codimension eight on a
closed connected eleven-manifold whose typical leaves are \(S^3\)
and whose remaining leaves are \(3\)-tori with faithful holonomy.
\end{proposition}
\begin{proof}
Use Section~\ref{tori} with \(H=\HH\), \(\R^3=\Imag\HH\) and
\(B(x,y)=\Imag(\overline x y)\) in the usual quaternionic basis.
On \(N\times S^3\times\mathbb{RP}^1\), where \(S^3\) consists of the
unit quaternions, take for each finite \(t\in\R\) the graphs
\[
                   u\longmapsto (n(tu,0),u,t),\qquad n\in N .
\]
They form a product foliation in translated coordinates, since the
translation can be undone for every \(u,t\). For \(a\in\Imag\HH\)
the tangent vector corresponding to \(ua\in T_uS^3\) is, by
\eqref{maurer},
\[
                     ((tua,-t^2a),ua,0).
\]
Here \(\overline u u=1\) accounts for the central component.
In the chart \(s=1/t\), multiplication by \(s^2\) gives the frame
\[
                     ((sua,-a),s^2ua,0)
\]
as \(a\) ranges over a basis. The central component makes this frame
independent throughout the \(s\)-chart. On the overlap it spans the
same planes as the finite chart. The resulting global real analytic
three-plane field is involutive by continuity, hence integrates by
the real analytic Frobenius theorem.

The field has zero component in \(\mathbb{RP}^1\), so every leaf
stays in one parameter slice. The finite graphs are therefore entire
leaves with trivial holonomy. At \(s=0\) only the central component
remains, and the leaves are exactly the central tori at fixed \(u\).
Their fundamental groups inject under projection to \(N\), whereas
the projection of each finite graph lifts to \(G\) by choosing a
representative of \(n\). Lemma~\ref{loop} applies since \(\dd s\) annihilates
the distribution and is nonzero on any transversal at \(s=0\).
\end{proof}

For the Euclidean left invariant metric on the group and the unit
round metric on the sphere, the frame calculation gives the exact
volume \(2\pi^2(1+t^2+t^4)^{3/2}\) of each finite graph in the
product metric. The slices \(s=\mathrm{const}\) give a deformation
of the central torus fibration on \(N\times S^3\). The change of
leaf type from \(\T^3\) to \(S^3\) proves nonrigidity directly.
By \cite[Theorem~1.1]{dHF}, a compact Hausdorff
foliation on a compact connected manifold is rigid if and only if
its generic leaf has vanishing first real cohomology.
Here \(H^1(\T^3;\R)\ne0\). The full
eleven-dimensional foliated manifold has non-Hausdorff leaf space by
\cite[Theorems~4.1--4.3]{Epstein}.
The analytic example cannot have property~(3) of Theorem~\ref{main},
since an analytic germ is determined by its Taylor series.

\section{Producing independent one-forms}\label{coframes}

Fix \(p\ge1\). On \(E=\R^{p+1}\) with basis \(e_0,\ldots,e_p\)
let \(Se_j=e_{j+1}\) for \(j<p\) and \(Se_p=0\). Let
\(\pi_+:E\to\R^p\) discard the zeroth coordinate. From now on use
\(H=\R\oplus\R\oplus E\) and
\begin{equation}\label{B}
 B((a,\xi,w),(a',\xi',w'))=
       \pi_+(aw'-a'w-\xi Sw'+\xi'Sw).
\end{equation}
This fixes a single nilmanifold \(N\) of dimension \(2p+3\).

\begin{lemma}\label{forms}
Let \(Q\) be a closed smooth manifold, \(D:V\to TQ\) a smooth
bundle injection of a rank \(p\) bundle, and \(\lambda\) an
\(\R^p\)-valued smooth one-form on \(Q\). If \(\lambda D\) is
invertible on a compact set \(K\), there exists a smooth \(b:Q\to H\)
such that \(B(b,\dd b)D\) is invertible on \(K\).
\end{lemma}

For comparison, Bhowmick \cite{Bhowmick} proves an \(h\)-principle
for maps transverse to an equiregular bracket-generating distribution.
Surjectivity of a projected differential on \(TQ\) alone would not
ensure surjectivity on \(D(V)\). We give a direct argument by first
approximating the form on all of \(TQ\) in an auxiliary model.

\begin{proof}
\emph{Step 1. An auxiliary group.}
Set \(Ae_j=(j+1)Se_j\) and \(R(\xi)=\exp(\xi A)\).
On \(\R\times E\) use the multiplication
\[
        (\xi,\eta)(s,v)=(\xi+s,\eta+R(\xi)v)
\]
and the form \(\theta=\pi_+R(-\xi)\dd \eta\). Fix smooth metrics on
\(TQ\) and \(V\) and use the Euclidean metric on \(\R^p\).
Write \(\|\cdot\|_\infty\) for the supremum of pointwise operator
norms. For every \(\varepsilon>0\) we claim there is a smooth
\(f:Q\to\R\times E\) with \(\|f^*\theta-\lambda\|_\infty<\varepsilon\).

Write \(\lambda\) as a finite sum of terms \(h\,\dd\phi\)
with \(h=(h_1,\ldots,h_p):Q\to\R^p\) and \(\phi:Q\to\R\) smooth. Indeed, use a
partition of unity in coordinate charts, extending each coordinate
by a cutoff equal to one near the support of its coefficient.
To handle all components of one term at a common frequency, put
\(c(\tau)=\cos\tau\). For each \(1\le j\le p\) choose a polynomial
\(P_j\) of degree at most \(p\) with
\[
 \int_0^{2\pi}R(c(\tau))\big(P_j(c(\tau))e_0+e_j\big)\,\dd\tau=0 .
\]
This linear system is solvable because \(R(c)e_0=(1,c,\ldots,c^p)\).
Its coefficient matrix is the Gram matrix of
\(1,c,\ldots,c^p\) in \(L^2[0,2\pi]\), positive definite since a
polynomial vanishing on \([-1,1]\) is zero. Let \(Y_j\) be the
periodic primitive of the integrand with \(Y_j(0)=0\).

For \(k\ge1\) set \(\tau=k^{p+1}\phi\) and define
\(g_k=(s,v)\) by
\[
 s=\frac{c(\tau)}{k},\qquad
 v=L_k\sum_{j=1}^p k^{j-p}h_jY_j(\tau),\qquad
 L_ke_\ell=k^{-(\ell+1)}e_\ell .
\]
Both \(s\) and \(v\) tend uniformly to zero. Since \(L_k A L_k^{-1}=A/k\),
we have \(R(-s)L_k=L_kR(-c(\tau))\). Differentiating gives
\[
 \pi_+R(-s)\dd v
 =h\,\dd\phi+
 \pi_+L_k\sum_{j=1}^p k^{j-p}R(-c(\tau))Y_j(\tau)\,\dd h_j .
\]
Indeed, differentiating \(Y_j\) leaves only \(e_j\) after cancellation
of the two exponentials and projection. Its coefficient is
\(k^{j-p}k^{p+1}k^{-(j+1)}=1\). The error is uniformly \(O(k^{-2})\)
since \(\pi_+L_k\) uses only indices \(\ell\ge1\).

For a previously fixed \(f=(\xi,\eta)\), the second component of the
left logarithmic differential of \(fg_k\) is
\[
 R(-s)R(-\xi)\dd \eta + R(-s)Av\,\dd \xi+ R(-s)\dd v .
\]
The sum of the first two differs from \(R(-\xi)\dd \eta\) by
\(O(k^{-1})\) uniformly. The constant may depend on the \(C^1\)
norm of the previously chosen \(f\), which is fixed before \(k\)
is selected.
Thus \((fg_k)^*\theta\) tends uniformly to \(f^*\theta+h\,\dd\phi\).
Starting at the identity, choose the frequencies successively, keeping
the error at each step below \(\varepsilon\) divided by the number
of terms. This proves the claim. On nonempty \(K\) the least singular
value of \(\lambda D\) has a positive minimum. Choosing
\(\varepsilon\|D\|_\infty\) below this minimum makes \(f^*\theta D\)
invertible there. If \(K\) is empty there is nothing to prove.

\emph{Step 2. Passing to the alternating form.}
Set \(\Lambda e_j=(j+1)e_j\), \(w=(I-\xi S)\Lambda\eta\), and \(b=(1,\xi,w)\).
After substituting \(\dd w=(I-\xi S)\Lambda\,\dd\eta-
S\Lambda\eta\,\dd\xi\) into \eqref{B}, the terms in \(\dd\xi\)
cancel because \(I-\xi S\) commutes with \(S\). Thus
\[
 B(b,\dd b)=\pi_+\big((I-\xi S)\dd w+Sw\,\dd \xi\big)
           =\pi_+(I-\xi S)^2 \Lambda\,\dd \eta .
\]
The lower triangular matrix \(C(\xi)=(I-\xi S)^2 \Lambda R(\xi)\) has
diagonal entries \(1,2,\ldots,p+1\) and first column \(e_0\).
Indeed the entries of \(\Lambda R(\xi)e_0\) are \((j+1)\xi^j\), and for
\(j\ge1\) the resulting coefficient is
\((j+1)-2j+(j-1)=0\). Hence \(\pi_+ C(\xi)=C_+(\xi)\pi_+\) with
\(C_+(\xi)\) invertible. It follows that
\(B(b,\dd b)=C_+(\xi) f^*\theta\), as required.
\end{proof}

\section{Replacing the leaf directions one chart at a time}\label{induction}

\begin{proof}[Proof of Theorem~\ref{main}]
Choose the cover \(U_1,\ldots,U_m\) in the theorem.
For the asserted bound, take a finite smooth triangulation of \(F\)
sufficiently subdivided that every open vertex star lies in a
trivializing chart. In a further barycentric subdivision color each
vertex by the dimension of its corresponding simplex. Its open star
lies in the old open star of any vertex of that simplex.
Two vertices of the same color have disjoint open stars since the
simplices indexing a chain have different dimensions.
The union for each color therefore trivializes \(TF\).

Choose compact sets \(K_i\subset U_i\) whose interiors still cover
\(F\), and smooth nonnegative functions \(\rho_i\) with
\(K_i\subset\rho_i^{-1}(0)\subset U_i\), obtained by subtracting
cutoff functions from one. Write \(x\) for the projection to \(F\),
\(t\in\R/2\pi\Z\) for the circle parameter and set
\[
  Q_i=F\times N^i,\quad M_i=Q_i\times S^1,\quad
  \delta_i=\psi(\rho_i(x)+1-\cos t),\quad
  E_i=\prod_{\ell=1}^i \delta_\ell^2 .
\]
One may take \(\psi(r)=r\) on \([0,\infty)\) for the first two
conclusions. To obtain all three, take
\(\psi(r)=\exp(-1/r)\) for \(r>0\) and \(\psi(r)=0\) for \(r\le0\).
For \(r\ge0\) both choices satisfy \(0\le\psi(r)\le r\), with
\(\psi(r)=0\) only at \(r=0\).

\paragraph{The inductive formula.}
On \(M_i\) we construct a smooth bundle injection
\(D_i:x^*TF\to TM_i\) with zero circle component and
\(\dd x\,D_i=E_i I\). Start with \(D_0\) the natural inclusion,
\(E_0=1\). On \(t\ne0\) its successors will parametrize the tangent
spaces to translated graphs of \(F\), with a scalar factor \(E_i\).

Suppose \(D=D_{i-1}\) is given. Write \(\delta=\delta_i\).
In smooth metrics \(D\) has the smooth left inverse
\(P_D=(D^*D)^{-1}D^*\).
Let \(\tau_i\) be a trivialization of \(TF\) over \(U_i\)
and \(\chi_i\) a smooth cutoff supported there and equal to one
near \(\rho_i^{-1}(0)\). Extended by zero,
\(\lambda=\chi_i(x)\tau_i(x)P_D\) is a global \(\R^p\)-valued
one-form on \(M_{i-1}\). Apply Lemma~\ref{forms} with
\[
  Q=M_{i-1},\qquad V=x^*TF,\qquad
  K=\{\delta=0\}=\rho_i^{-1}(0)\times N^{i-1}\times\{0\}.
\]
Indeed \(\lambda D=\tau_i(x)\) on \(K\), even if an earlier scale
vanishes there. We obtain \(b:M_{i-1}\to H\) with
\(B(b,\dd b)D\) invertible on \(K\).

Identify \(M_i\) with \(M_{i-1}\times N\) by moving the circle
factor. On \(\delta>0\) the map
\begin{equation}\label{translate}
  \Phi_i:(y,n)\longmapsto (y,n g_i(y)),\qquad
            g_i(y)=(b(y)/\delta(y),0)\in G
\end{equation}
is a diffeomorphism with inverse using \(g_i^{-1}\).
For \(X\in T_xF\) write \(V=D_y(X)\). Left trivialization of the
last factor identifies \(T_{(y,n')}M_i\) with
\(T_yM_{i-1}\oplus H\oplus\R^p\). In this splitting define
\begin{equation}\label{recursive}
 D_i(X)=\big(\delta^2 V,\ \delta\,\dd b(V)-b\,\dd \delta(V),\
                           -B(b,\dd b(V))\big).
\end{equation}
The right side is independent of \(n'\) in that trivialization.
If \(\delta>0\), then at \(n'=ng_i(y)\) it equals
\(\delta^2(\Phi_i)_*(V,0)\). Indeed the new component before scaling is
the left logarithmic derivative of \(g_i\), since \(n\) is held fixed.
In its central component one has
\[
 \delta^2 B\big(b/\delta,\dd(b/\delta)\big)=B(b,\dd b)
\]
by alternation. This cancellation removes the derivative of the
possibly vanishing scale from the central component.

Formula \eqref{recursive} is smooth everywhere. For \(\delta>0\) the old
component ensures injectivity. At \(\delta=0\) one has \(\dd \delta=0\)
by nonnegativity. Only the central component remains and it is an
isomorphism onto \(\R^p\). This proves injectivity also where several
scales vanish simultaneously. The old component gives
\(\dd x\,D_i=E_i I\).

\paragraph{The product region.}
On \(t\ne0\), apply \(\Phi_1,\ldots,\Phi_i\) in order, extending
each by the identity on the later factors. This composite carries
the product fibers \(F\) to graphs over \(F\).
If \(J_i\) denotes their differential with respect to the graph
parameter \(x\), evaluated at the image point, then
\(D_i=E_i J_i\) by the pushforward calculation. Here all translations
fix \(x,t\), so the factors in \(E_i\) are unchanged.
Consequently \(\im D_m\) is involutive on \(t\ne0\).
Its Frobenius tensor is smooth and vanishes on this dense set.
It therefore vanishes on all of \(M_m\), giving a smooth foliation
\(\F\) by Frobenius' theorem. The parameter is constant on each
leaf. The graphs on \(t\ne0\) are entire leaves with trivial holonomy.

\paragraph{The limiting tori.}
At \(t=0\) one has \(E_m=0\) for every \(x\), so \(x\) too is
constant along each leaf there. For this fixed \(x\) choose
\[
                    j=\max\{i:\rho_i(x)=0\}.
\]
At step \(j\) formula \eqref{recursive} gives precisely the tangent
space of a central orbit in factor \(j\), with all previous
coordinates fixed. For \(i>j\) the scales are positive over a
neighborhood of \((x,0)\) in \(F\times S^1\), independently of
the nilmanifold coordinates. Thus on this neighborhood the remaining
steps just push forward the step \(j\) distribution times the point
foliations by the diffeomorphisms \eqref{translate}. In the fiber
over \((x,0)\), undoing these maps carries every integral path into
one central torus with all other coordinates fixed. Conversely each
such torus maps to a connected integral manifold of full leaf
dimension. This identifies the maximal leaves even at overlaps.
Their projections to factor \(j\) are diffeomorphisms onto central
orbits since the later steps leave that factor unchanged.

\paragraph{Holonomy.}
For each limiting leaf \(L\) choose the global map
\(P=\mathrm{pr}_{j}:M_m\to N\) using its index \(j=j(L)\).
On this leaf the projection
is \(\pi_1\)-injective by Section~\ref{tori}. On any graph with
\(t\ne0\) the projection lifts to \(G\). In fact, if \(n_j\) is its
initial constant coordinate and \(\widetilde n_j\) is a representative
in \(G\), the lift is \(\widetilde n_j\,g_j(y(x))\), where \(y(x)\)
is the already translated point of \(M_{j-1}\).
The later steps do not change this formula. Thus every loop on the
graph has null-homotopic projection, regardless of \(\pi_1(F)\).
Every small transversal at \(t=0\) meets \(t\ne0\), since
\(\dd t\) is nonzero and annihilates the distribution.
Lemma~\ref{loop} proves faithfulness. Hence
\[
         B_{\F}=Q_m\times\{0\},\qquad
         \Hol(L)\cong\Z^p\quad(L\subset B_{\F}).
\]
The connectedness assertions follow from the product descriptions.
No bundle structure on \(B_{\F}\) is required, and \(j\) need not
be locally constant. Holonomy \emph{within} \(B_{\F}\) can be
different. For instance, if \(K_m\) has nonempty interior, then over
that interior at \(t=0\) the last central orbits form a bundle and
have trivial holonomy in the restricted foliation.

\paragraph{Taylor series of the return maps.}
Use the exponential choice of \(\psi\), smooth and flat at zero
since every power of \(1/r\) times \(\exp(-1/r)\) tends to zero
as \(r\downarrow0\). Fix a limiting leaf and
undo the steps after \(j\) in the neighborhood used above.
Along the resulting torus both \(\delta_j\) and its differential vanish
to infinite order in all variables. Hence the old and horizontal
components in \eqref{recursive} vanish to infinite order there.
The central block is invertible on a neighborhood of the torus.
Trivialize the central torus bundle over a small horizontal ball
and take product coordinates \((z,w)\) about the entire leaf,
where \(z\in\T^p\) and \(w=0\) defines the leaf. The central basis
consists of the coordinate fields in \(z\). In this chart the
vertical components differ from the left-trivialized central
components by smooth multiples of the horizontal ones. Inverting
the vertical block writes the distribution as
\[
  \dot w=C(z,w)\dot z,\qquad
  \|C(z,w)\|\le A_a |w|^a
  \quad (|w|\le r_0,\ a=1,2,\ldots).
\]
The coordinates \(w\) include local coordinates for \(x,t\). Flatness of
\(\delta_j\) and its differential and compactness of the torus
give uniform bounds on a sufficiently small closed tube.

Represent any element of \(\pi_1(\T^p)\) by a smooth loop
\(z:[0,1]\to\T^p\) of length \(\ell\). Up to the first exit from
the tube, Gronwall's inequality gives
\(\lvert w(s)\rvert\le |w(0)|\exp(A_1\ell)\). If
\(|w(0)|<r_0\exp(-A_1\ell)\), this rules out an exit, so the lift
exists on the entire interval. Integration now gives
\[
 |w(1)-w(0)|\le A_a\ell\exp(aA_1\ell)|w(0)|^a
 \qquad(a\ge1).
\]
The endpoint map is the holonomy on the fiber transversal.
Its Taylor series is the identity. This persists under changing
transversals and restoring the later translations, since finite
jets respect smooth conjugacy.

Finally \(M_m\) is closed and connected of dimension \(p+1+m(2p+3)\).
For larger codimension take the product with the point foliation of
a torus of the additional dimension. Holonomy acts trivially in
the added coordinates and all the stated properties persist.
\end{proof}

\paragraph{A volume estimate.}
There is also a direct way to see the bad set. Fix metrics on \(F\)
and \(M_m\). The least singular value of \(D_m\) has a positive
lower bound \(c\) by compactness. At every \(x\) some \(\rho_i(x)=0\),
so \(E_m\le C(1-\cos t)^2\) for a uniform \(C\).
Using Riemannian densities, so that no orientation is needed, we
obtain from \(J_m=D_m/E_m\) for each graph at \(t\ne0\)
\[
             \vol(L)\ \ge\
        (c/C)^p(1-\cos t)^{-2p}\vol(F).
\]
In particular the divergence is uniform in the graph labels.
This also detects infinite holonomy by \cite[Theorem~4.2]{Epstein},
whereas Lemma~\ref{loop} gives the stronger assertion of faithfulness.

\paragraph{Homology of a limiting leaf.}
The tori in both constructions are rationally null-homologous in
the ambient manifold, as suggested by the obstruction in
\cite[Theorem~1]{EMS}. Indeed,
\([(b,0),(b',0)]=(0,2B(b,b'))\), and in both models each standard
basis vector of \(\R^p\) occurs as \(B(b,b')\) for integral inputs.
Thus twice the first central circle is zero in \(H_1(N;\Z)\).
A central torus is the image of the product of this circle with
\(\T^{p-1}\) under the action of the remaining central directions
on \(N\). By naturality of the cross product, twice its fundamental
class maps to zero in \(H_p(N;\Z)\). In the general construction
the later translations on the fiber over \((x,0)\) are isotopic
to the identity there, by scaling their group coordinates to zero.
Hence the same conclusion holds for the translated tori.

\section{A question in codimension four}

In codimension two a smooth compact foliation of a closed manifold
has finite holonomy on every leaf by Edwards, Millett and Sullivan
\cite[Theorem~2]{EMS} and Vogt \cite[Theorem~III]{V76}.
In codimension three the example of Epstein and Vogt \cite{EV}
has circle leaves. Taking products with point foliations increases
codimension but leaves the fundamental groups unchanged.
A simply connected leaf would automatically be typical.
Even allowing one more transverse direction than in the circle
example, we leave the following question open. We do not assert
that four is the smallest possible codimension.

\begin{question}
Does a closed connected smooth manifold admit a \(C^\infty\)
foliation of codimension four with all leaves compact, at least one
simply connected leaf, and at least one leaf of infinite holonomy?
Can this be done in dimension six with typical leaf \(S^2\)?
\end{question}


\clearpage
\begin{thebibliography}{99}
\bibitem{Bhowmick}
A.~Bhowmick,
\href{https://doi.org/10.2140/pjm.2024.330.207}{The \(h\)-principle
for maps transverse to bracket-generating distributions},
\emph{Pacific J. Math.} \textbf{330} (2024), 207--231.

\bibitem{dHF}
M.~del Hoyo and R.~Loja Fernandes,
\href{https://doi.org/10.1090/proc/14567}{On deformations of compact foliations},
\emph{Proc. Amer. Math. Soc.} \textbf{147} (2019), 4555--4561.

\bibitem{EMS}
R.~Edwards, K.~Millett and D.~Sullivan,
\href{https://doi.org/10.1016/0040-9383(77)90028-3}{Foliations with all leaves compact},
\emph{Topology} \textbf{16} (1977), 13--32.

\bibitem{Epstein}
D.~B.~A. Epstein,
\href{https://doi.org/10.5802/aif.607}{Foliations with all leaves compact},
\emph{Ann. Inst. Fourier (Grenoble)} \textbf{26} (1976), no.~1, 265--282.

\bibitem{EV}
D.~B.~A. Epstein and E.~Vogt,
\href{https://doi.org/10.2307/1971187}{A counterexample to the periodic
orbit conjecture in codimension \(3\)},
\emph{Ann. of Math.} (2) \textbf{108} (1978), 539--552.

\bibitem{Gogolev}
A.~Gogolev,
\href{https://doi.org/10.3934/jmd.2011.5.747}{Partially hyperbolic
diffeomorphisms with compact center foliations},
\emph{J. Mod. Dyn.} \textbf{5} (2011), 747--769.

\bibitem{Langevin}
R.~Langevin,
\href{https://www.foliations.org/surveys/FoliationProblems1992.pdf}{A list
of questions about foliations}, in \emph{Differential Topology,
Foliations, and Group Actions} (Rio de Janeiro, 1992),
Contemp. Math. \textbf{161}, Amer. Math. Soc., Providence, RI, 1994,
59--80. \href{https://doi.org/10.1090/conm/161/01492}{Question A.1.2} (E.~Vogt).

\bibitem{Sullivan}
D.~Sullivan,
\href{https://doi.org/10.1007/BF02684317}{A counterexample
to the periodic orbit conjecture},
\emph{Publ. Math. Inst. Hautes \'Etudes Sci.} \textbf{46} (1976), 5--14.

\bibitem{V76}
E.~Vogt,
\href{https://doi.org/10.1007/BF01184305}{Foliations
of codimension \(2\) with all leaves compact},
\emph{Manuscripta Math.} \textbf{18} (1976), 187--212.

\bibitem{Vogt}
E.~Vogt,
\href{https://doi.org/10.1007/BF01168511}{The first cohomology group of
leaves and local stability of compact foliations},
\emph{Manuscripta Math.} \textbf{37} (1982), 229--267.
\end{thebibliography}
\end{document}